\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mean-preserving subdivisions in the minimum-overlap problem},pdfauthor={Chengyi Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\title{Mean-preserving subdivisions\\ in the minimum-overlap problem}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study when a balanced step profile can lower its maximum
overlap by subdividing cells while preserving their means.
At isolated maximizing lags, the presence of a free pair at every
maximizer is necessary and sufficient for arbitrarily small
improvement. The same criterion holds with one maximizing
plateau. There, bisection is possible exactly when a specific
first-variation row is nonzero. Trisection and every finer equal
subdivision are possible in both cases. For several plateaus,
nonnegative linear dependencies among those rows impose pointwise
autocorrelation inequalities. Under a rank condition these suffice
for a second-order correction of a prescribed first-order direction.
\end{abstract}

\section{Overlap and refinement}

The continuous version of Erdős's minimum-overlap problem minimizes
the largest cross-correlation of a mass-one function on an interval
of length two with its bounded complement \cite{haugland,white}.
Step profiles occur in computational constructions \cite{ledger,samar}.
We fix a profile and preserve its mean on every coarse cell.
This is a local refinement problem. The examples below illustrate
the structure at active shifts.

Use \(n\) unit cells \(i+[0,1)\), \(0\le i<n\), with heights
\(0\le f_i\le1\) and \(\sum_i f_i=n/2\). On these cells set
\(g_i=1-f_i\), and extend both functions by zero. Write
\(C_f(t)=\int f(x)g(x-t)\,dx\) and \(M=\max_t C_f(t)\).
The value in length-two coordinates is \(2M/n\).
Define
\[
 I=\{i:0<f_i<1\},\quad S=\{k\in\mathbb Z:C_f(k)=M\},\quad
 E=\{k:k,k+1\in S\}.
\]
The overlap is affine between integer knots: the length of each
pairwise intersection is piecewise linear with integer breaks.
On an equal \(m\)-subdivision the same assertion holds at the
knots in \(m^{-1}\mathbb Z\).

Let \(h\) be a bounded mean-zero perturbation on each cell.
Feasibility forces \(h_i=0\) for \(i\notin I\). Set
\(H_i(s)=\int_0^s h(i+u)\,du\), \(0\le s\le1\).
On the free indices define the rows
\[
 U_{ki}=g_{i-k-1}-g_{i-k},\quad V_{ki}=f_{i+k+1}-f_{i+k},
 \qquad D_k=U_k+V_k,\quad W_k=U_k-V_k.
\]
Writing \(R_h(t)=\int h(x)h(x-t)\,dx\), one has the exact identity
\begin{equation}
 C_{f+h}(k+s)-C_f(k+s)
   = U_k H(s)+V_k H(1-s)-R_h(k+s).
 \label{eq:variation}
\end{equation}
Indeed the two linear integrals split in each cell at \(s\)
and \(1-s\) respectively. Both primitives vanish at either endpoint,
so strict improvement forces \(R_h(k)>0\) at each \(k\in S\).
This requires \(S\subset I-I\), even for measurable refinements.

\begin{theorem}\label{th:main}
If \(E=\varnothing\) or \(|E|=1\), a strict mean-preserving refinement
exists exactly when \(S\subset I-I\). In the sufficient case:
\begin{itemize}
\item If \(E=\varnothing\), every equal subdivision factor \(m\ge2\) works.
\item If \(E=\{k\}\) and \(D_k\ne0\), every equal factor \(m\ge2\) works.
\item If \(E=\{k\}\) and \(D_k=0\), exactly the equal factors \(m\ge3\)
work, so the first dyadic factor is four.
\end{itemize}
Each existence result holds at arbitrarily small \(L^\infty\) distance.
\end{theorem}

\section{Pointwise conditions and a second-order correction}

Call \(\lambda=(\lambda_k)_{k\in E}\ne0\) a stress if
\(\lambda_k\ge0\) and \(\sum_k\lambda_kD_k=0\).
The following proposition holds with any number of active edges.

\begin{proposition}\label{prop:steer}
Every strict refinement satisfies
\begin{equation}
 \sum_{k\in E}\lambda_k
       \bigl[R_h(k+s)+R_h(k+1-s)\bigr]>0
       \qquad(0\le s\le1)
 \label{eq:stress}
\end{equation}
for every stress, with \(h\) the change in height.
Conversely, fix an equal \(m\)-subdivision and a mean-zero
step direction \(h\) supported on \(I\), with zero first variation at
the interior fine knots of the active plateaus and \(R_h>0\) on \(S\).
Suppose the rows \(W_k,\ k\in E\), are linearly independent.
If \eqref{eq:stress} holds at \(s=j/m\), \(1\le j<m\), then
there is a step direction \(w\) on the same grid such that
\(f+\delta h+\delta^2w\) strictly improves for all sufficiently
small \(\delta>0\).
\end{proposition}

\begin{proof}
For necessity, add \eqref{eq:variation} at the two reflected
fine offsets and sum with weights \(\lambda_k\), so the entire
linear variation cancels. Each tested coarse score is \(M\).

For sufficiency fix a pair \(s,1-s\) and let \(r,r'\) be the
vectors of autocorrelations appearing in \eqref{eq:stress}.
The strict inequality \(Dc<(r+r')/2\) is solvable by the
separation theorem: otherwise the affine space
\((r+r')/2-\operatorname{im}D\) can be separated from the open
positive orthant by a nonzero \(\lambda\ge0\) with \(\lambda D=0\).
Solve \(We=(r-r')/2\) by full row rank. Take the primitive of \(w\)
to have values \(c+e,c-e\) at the reflected offsets, taking \(e=0\)
when they coincide. The linear terms there are \(Dc+We,Dc-We\),
strictly below \(r,r'\). Interpolate each primitive linearly on
the grid with endpoint values zero and differentiate.

The coefficient of \(\delta^2\) in the overlap change is strictly
negative at every old maximizing fine knot, including the aligned
knots by \(R_h>0\) on \(S\). Feasibility and all remaining
fine-knot inequalities follow for small \(\delta\) by the free-cell
slack and the finite grid. The maximum off the support is zero.
Linear interpolation handles every translation.
\end{proof}

If \(S\subset I-I\) and \(D_k b<0\) for one vector \(b\) and
every active edge, a sufficiently fine dyadic subdivision
improves. To see this, use the waveform \(p\) equal to \(1,-1\)
on the two half-cells. Its primitive \(P(s)=\min(s,1-s)\) is
symmetric. Add a common waveform \(Aq\) to all the \(b_i p\),
where \(q\) alternates \(1,-1\) on dyadic subcells of the middle
half, has mean zero on each middle quarter, and vanishes outside.
It is orthogonal to \(p\), with squared norm \(1/2\).
Fix \(A\) large enough to make all aligned autocorrelations
positive, using one free pair at each active lag. The primitive
of \(q\) is supported in the middle half, with supremum as small as
the dyadic mesh. Choose this mesh so that its linear variation
is smaller than the strictly negative \((D_kb)P(s)\) there.
Now scale down the height changes. This also proves the
first-variation criterion for the open plateaus: necessity of
\(D_k b<0\) for such a common strict descent direction follows
by integration in \(s\), taking \(b=\int_0^1 H(s)\,ds\).

\section{Proof of the sharp subdivision criterion}

For \(m\ge2\), on the fine cells indexed by \(0\le r<m\) use
\(p_r=m-1-2r\). Its primitive is symmetric and positive on
the open cell, with partial sums \(j(m-j)\).
If \(D_k\ne0\), choose \(a_i>0\) with \(D_k a\ne0\)
and flip the overall sign to make \(D_k a<0\).
The direction \(h_i=a_i p\) gives strict first-order descent
at each interior plateau knot. Since all \(a_i\) have the same
sign, its autocorrelation is positive on \(S\). With only
isolated maxima the latter argument alone suffices. Scale the
direction down for feasibility and to preserve slack elsewhere.

Now assume \(D_k=0\) and \(S\subset I-I\).
An edge cannot touch lag zero. On \(I\), \(D_{0i}=g_{i-1}+f_{i+1}-1\)
and \(D_{-1,i}=1-g_{i+1}-f_{i-1}\). If either vanishes identically,
the left neighbor of every free cell is free exactly when the
right neighbor is free. A free pair at distance one would
propagate left indefinitely. Also \(W_k\ne0\): otherwise \(U_k=V_k=0\).
A free pair \(i-j=k\) gives \(g_{j-1}=g_j\) from \(U_{ki}=0\)
and then \(f_{i-1}=f_i\) from \(V_{k,j-1}=0\). This again
propagates the free pair past the boundary.

A bisection necessarily has changes \((a_i,-a_i)\) in each
cell. The first variation at \(k+1/2\) vanishes because \(D_k=0\),
and
\(R_h(k+1/2)=-[R_h(k)+R_h(k+1)]/2\).
Both aligned terms must be positive. Hence the midpoint score
increases, ruling out bisection at any amplitude.

For \(m\ge3\), put \(q_r=\mathbf1_{r=0}+\mathbf1_{r=m-1}-2/m\).
The mean-zero waveforms \(p,q\) have opposite parity under
reversal and are orthogonal. Choose a free pair of distinct
indices at signed difference \(k\), and choose a nonzero vector
\(b\) on this pair with \(W_k b=0\). Name a member with
\(b_v\ne0\) by \(v\) and the other by \(u\). Set
\[
 h_i=a_i p+b_i q,\qquad
 a_u=T,\quad a_i=c/T\ (i\ne u),\quad
 c\|p\|^2>|b_u b_v|\|q\|^2,\quad c>0.
\]
All pairwise aligned inner products are positive on the free
cells. Since the primitives of \(p,q\) are symmetric and
antisymmetric respectively, the linear variation on the
plateau vanishes.

The shifted cross term from \(p\) against \(q\) at difference
\(k\) is \(z_j/m\) for
\[
 z_j=\sum_{r=j}^{m-1}p_r q_{r-j}
     =p_j+(2/m)j(m-j),\qquad 1\le j<m.
\]
Reversing the roles of \(p,q\) negates it.
The sum with its reflected offset has
\(z_j+z_{m-j}=-2+(4/m)j(m-j)>0\).
In the autocorrelation pair in \eqref{eq:stress}, the only
term of order \(T\) is the product of the \(p\) amplitude at
\(u\) and the \(q\) amplitude at \(v\). There is no self-product
at lag \(k\) or \(k+1\), and \(|k|\ne|k+1|\).
The other products are bounded. The leading term is
\(\pm T b_v(z_j+z_{m-j})/m\), with orientation sign independent
of \(j\). Choose the sign of \(b\) and then a finite \(T\)
to make all these pairs positive. Proposition~\ref{prop:steer}
applies because \(W_k\ne0\). This proves Theorem~\ref{th:main}.

The construction also covers \(E=\{k,-k-1\}\) for \(k\ge1\)
when both \(D\) rows vanish and \(S\subset I-I\).
Let \(e_j\) be the coordinate row at \(j\) restricted to \(I\).
Zero extension gives \(U_{-k-1}=V_k+e_{n-1-k}\) and
\(V_{-k-1}=U_k+e_k\). The two zero rows force
\(e_k=e_{n-1-k}=0\). The linear variation at the second plateau
is the reflection of the first, and the autocorrelation is even.
Solve the correction for the first edge alone and transfer it by reflection.

\section{Obstructions and rational examples}

In the presence of a stress, no perturbation \(h_i=a_i p\)
using a common waveform gives strict improvement. The integrated
linear variation on the stressed collection of plateaus is zero.
The integral of \(R_h\) over each unit plateau is zero as well:
the contribution from pairs at difference \(k\) is proportional
to \(\int p(s)\int_0^s p(u)\,du\,ds=0\), and pairs at \(k+1\)
give its negative. Thus the weighted plateau average remains \(M\).

There is a pointwise obstruction allowing distinct waveforms.
Fix an even number \(\ell\) and in each cell extend an arbitrary
waveform on its first \(1/\ell\) block by alternating signs.
At \(s=1/\ell\) a block translation negates a factor, giving
\[
 R_h(k+s)=-(1-s)R_h(k)-sR_h(k+1),\qquad
 R_h(k+1-s)=-sR_h(k)-(1-s)R_h(k+1).
\]
Strict descent at the aligned knots would contradict
\eqref{eq:stress}. This includes cell-dependent phases of a shared
integer-frequency sinusoid. The stress test and the sufficient
correction leave open an unconditional analogue of
Theorem~\ref{th:main} for several consecutive plateaus.

For \(f=(0,2,2,3,2,0)/3\), the active lags are \(-2,-1,1,2,3\).
A bisection improving at the aligned knots requires the three
free-cell amplitudes to have the same sign. The row \(D_{-2}\)
has all positive entries there, and \(D_2\) has nonpositive
entries with some strict. Either sign increases a plateau midpoint.
On thirds add \((2,-2,0),(1,-2,1),(0,-2,2)\) divided by 21
on the three free cells. The normalized peak falls from
\(1617/3969\) to \(1616/3969\).

For \(f=(0,0,1,0,2,1,1,0,2,1,2,2)/2\), the only active edge
is \(3\) and \(D_3=0\). On free cells \(2,5,6,9\), add
\((-4,4,0),(-2,0,2),(1,0,-1),(-4,4,0)\) divided by 16.
The normalized peak falls from \(672/1152\) to \(671/1152\).
A second trisection of this profile uses the direction and
second-order correction in Proposition~\ref{prop:steer}.
With the same free-cell order use amplitudes
\((1/3,3,1/3,1/3)\) for \(p=(1,0,-1)\) and add
\(q=(1,-2,1)\) on cell 2. The second-order term is \(5q\)
on cell 5 only. At \(\delta=1/100\) the normalized peak is
\(18899999/32400000\) with sole fine maximizing lag 10;
omitting the correction gives \(945043/1620000>7/12\).
All stated peaks are checked by exact rational convolution
at every signed fine lag.

\section*{Sources and contributions}

Haugland and White provide the continuous problem and its
optimization context. The cited Tao ledger and Samar data concern
numeric bounds. Earlier MathLab notes developed the free-pair and
plateau criteria; an OpenAI model produced the single-edge
construction and steering argument. Chengyi Fang directed the
research project and its publication scope. Codex checked the
derivations, prepared the paper and reproduced the rational examples.
The attached programs use standard-library rational arithmetic.

\end{document}